\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=.96in,top=.96in,bottom=.95in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{102E46}
\definecolor{marine}{HTML}{036764}
\usepackage[colorlinks,linkcolor=marine,citecolor=marine,urlcolor=marine]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\pd}[1]{\paragraph{\color{ink}#1}}
\newcommand{\opening}[3]{%
\markright{\small\sffamily\color{marine}#1 \hfill \color{ink} \footnotesize RESEARCH DRAFT\hspace{1.4em}}
\thispagestyle{plain}
\noindent{\sffamily\color{marine}\small\bfseries #2\hfill DECEMBER 2026}
\par\smallskip\hrule height .65pt\relax
\vspace{13pt}
\noindent{\sffamily\color{ink}\LARGE\bfseries\raggedright #3\par}
\medskip\noindent{\sffamily\small\color{marine} AI-generated research draft for independent checking \enspace$\cdot$\enspace No human review claimed}\par\medskip}

\newcommand{\one}{\mathbf{1}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\cl}{\mathcal L}
\newcommand{\bari}{\bar{\imath}}
\newcommand{\barj}{\bar{\jmath}}
\begin{document}
\opening{Independent deletions and the range of a walk}{PROBABILITY \enspace / \enspace COMBINATORICS}
{Alternating signs uniquely minimize the expected range after independent deletions}
\begin{abstract}
Choose a word of plus and minus signs. Keep each sign independently with probability $r$ and walk one step in the indicated direction for each surviving sign. Which word minimizes the expected distance between the highest and lowest points visited? For every positive length and $0<r<1$, exactly the two alternating words do. We prove a stronger statement. Fold the original walk about any interior integer height before sampling. For every strip of at least two sites, this strictly increases the probability of staying inside the strip from a uniform starting site. A reflection basis expresses the improvement as a sum of nonnegative terms. We give two counterexamples with a fixed number of survivors and a connection to counting distinct subsequences.
\end{abstract}

\section{Folding before deletion}
Let $w\in\{-1,1\}^n$ have partial sums $P_i$ with $P_0=0$. For $I\subseteq\{1,\ldots,n\}$ let $D(w,I)$ be the range of $\sum_{j\in I,\ j\le i}w_j$ over $0\le i\le n$, meaning maximum minus minimum. For $m$ sites and weights $a,c$ define
\[
  \cl_m(w)=\sum_I a^{n-|I|}c^{|I|}\big(m-D(w,I)\big)_+ .
\]
For retention probability $r$, set $a=1-r,c=r$. Then $\cl_m(w)$ counts, in expectation, the admissible starting sites in $\{1,\ldots,m\}$ for the retained walk. Divide by $m$ to obtain the probability of confinement from a uniform start. Write $D_w$ for the random range in this model.

For an integer $b$ strictly between $\min P$ and $\max P$, define $F_bw$ by its partial sums
\[
                   P'_i=|P_i-b|-|P_0-b| .
\]
Its increments are again signs. The fold acts on the prescribed walk, before sampling $I$.
\begin{theorem}\label{thm:fold}
Fix $n\ge1$, $m\ge2$ and $a,c>0$. Every such fold gives
$\cl_m(F_bw)>\cl_m(w)$. At length $n$, precisely the alternating words maximize $\cl_m$.
\end{theorem}
In fact a fold reduces the original range to $\max\{\max P-b,b-\min P\}$. It therefore suffices to prove the strict inequality. Repeating until the range is one leaves an alternating word. Negating all signs preserves the score. Folding at a nearest integer to the midpoint takes at most $\lceil\log_2 n\rceil$ folds.
\begin{corollary}\label{cor:expect}
For $n\ge1$ and $0<r<1$, the only minimizers of $\E D_w$ are the alternating words. They maximize $\E g(D_w)$ for every nonincreasing convex $g$ on $[0,n]$.
\end{corollary}
\begin{proof}
Take $m=n+1$ for the first assertion. On $\{0,\ldots,n\}$ one has
\[
g(t)=g(n)+s_n(n-t)+\sum_{k=1}^{n-1}(s_k-s_{k+1})(k-t)_+,\qquad
s_k=g(k-1)-g(k).
\]
The coefficients are nonnegative, and $\cl_1=a^n$ is independent of the word.
\end{proof}
A related comparison of expected ranges is the Pascal principle for insertion of prescribed jumps into a symmetric random walk \cite[Theorem~1.1]{CS}. Here every potential step has a prescribed sign. Only the decision to make it is random. Section~\ref{sec:counts} explains a special case already implied by a classical extremal theorem on subsequences.

\section{Comparing ordered paths}
Let $S_{i,i+1}=1$ with all other entries zero. Put $A=aI+cS$, $B=A\tr$ and let $K_w$ be the product in reading order, with $+$ represented by $A$ and $-$ by $B$. Write $J$ for reversal of site order, $\bari=m+1-i$ and $\one$ for the all-ones column. Then
\begin{equation}\label{eq:strip}
               K_{-w}=JK_wJ,\qquad \cl_m(w)=\one\tr K_w\one.
\end{equation}
Indeed a mask $I$ allows exactly $(m-D(w,I))_+$ starting sites, and expanding the product counts each allowed path with its weight. This identity holds for every real $a,c$ and $m\ge1$. We assume $a,c>0$ and $m\ge2$ below.

Each product is nonnegative, with nonnegative ordered two-by-two minors and strictly positive principal two-by-two minors. This holds for the bidiagonal factors. For products use Cauchy--Binet, keeping the principal term for strictness. If $w$ has $p$ pluses and $q$ minuses then $(K_w)_{ij}>0$ exactly for $-q\le j-i\le p$, since a monotone subsequence realizes each such displacement.

Call a word a \emph{meander} if its partial sums are nonnegative, and a \emph{return} if in addition its final sum is zero.
\begin{lemma}\label{lem:ratio}
For a meander the entries of $f=K_w\one$ satisfy $f_i\ge f_{\bari}$ whenever $i<\bari$. For a return the ratios $K_{ij}/K_{\bari\barj}$, with $K=K_w$, are nonincreasing in either index with the other fixed on their common support. For a nonempty word the respective endpoint inequalities $f_1>f_m$ and $K_{11}>K_{mm}$ are strict.
\end{lemma}
\begin{proof}
Change a block $-+$ to $+-$ with fixed prefix and suffix products $C,E$. The old and new matrices are $V=CBAE$ and $U=CABE$, and
\begin{equation}\label{eq:swap}
                 U_{ij}-V_{ij}=c^2(C_{i1}E_{1j}-C_{im}E_{mj}).
\end{equation}
The supports coincide. For fixed $j$, $V_{\cdot j}=Cv$ for some $v\ge0$. For $i<i'$,
\[
 C_{i1}(Cv)_{i'}-C_{i'1}(Cv)_i
    =\sum_s v_s(C_{i1}C_{i's}-C_{i'1}C_{is})\ge0 .
\]
The inequality reverses with column $m$ in place of column $1$. Thus $U_{ij}/V_{ij}$ is nonincreasing in $i$ on its support. The rows of $E$ give the other index. The row-sum ratio satisfies the same monotonicity in $i$ by using $E\one$ for the last factor. Changing just the last letter from minus to plus also gives this row-sum comparison since the vector difference is $c(C_{\cdot1}-C_{\cdot m})$.

For a meander the number of pluses in every prefix of $w$ dominates the corresponding count for $-w$. Hence we may pass from $-w$ to $w$ by the preceding changes. Match the existing pluses in order to the first target pluses, moving them left into place from first to last. Create any missing pluses at the end, moving each to the next target. Multiply the row-sum ratios. The product $f_i/f_{\bari}$ is nonincreasing, and the ratio at $\bari$ is reciprocal to that at $i$. If $w$ is nonempty the first letter must change. At this change $C=I$, so the endpoint ratios strictly straddle one by \eqref{eq:swap} or the one-letter formula. This gives strictness after multiplication.

For a return no end changes are needed. The entrywise ratios multiply on a common support. To compare $(1,1)$ to $(m,m)$ move along the diagonal through the first off-diagonal, which is positive throughout for a nonempty return. At the swap changing the first letter, the two endpoint ratios strictly straddle one by \eqref{eq:swap} and positivity of the diagonal of $E$. The final ratios are reciprocal, giving $K_{11}>K_{mm}$.
\end{proof}

\section{Reflection and strict gain}
Use the orthonormal basis with vectors
\[
       E_i=(e_i+e_{\bari})/\sqrt2,\qquad
       O_i=(e_i-e_{\bari})/\sqrt2\qquad(i<\bari)
\]
and the middle unit vector if $m$ is odd. Here $J$ acts by $-1$ on the $O_i$ and $+1$ elsewhere.
\begin{lemma}\label{lem:reflect}
In this basis $K_w\one$ for a meander and $K_w$ for a return are entrywise nonnegative. For a nonempty meander the $O_1$ component is positive. For a nonempty return both entries joining $E_1$ to $O_1$ are positive.
\end{lemma}
\begin{proof}
The vector assertions follow from Lemma~\ref{lem:ratio}. For a return let
\[
       x=K_{ij},\quad y=K_{i\barj},\quad z=K_{\bari j},\quad t=K_{\bari\barj},
                 \qquad i<\bari,\ j<\barj .
\]
The three possibly problematic entries are nonnegative precisely when
\begin{equation}\label{eq:four}
                x+t\ge y+z,\qquad x-t\ge|y-z| .
\end{equation}
We have $xt\ge yz$ and zeros occur in reflected pairs. The empty return gives the identity. For a nonempty return and $x,t>0$ one can move from $(i,j)$ to $(\bari,\barj)$ in unit coordinate increases inside $|i-j|\le p$, where $p=q\ge1$. At the boundary take the inward step, which must be available since the destination lies in the band. The ratio comparison gives $x/t\ge t/x$, hence $x\ge t$. This suffices if $y=z=0$. If $x=t=0$, then all four entries vanish.

When $y,z>0$ we have $x/t\ge\max(y/z,z/y)$ by the one-coordinate comparisons. Write $(x,t)=\sqrt{xt}(e^u,e^{-u})$ and $(y,z)=\sqrt{yz}(e^v,e^{-v})$. Then $u\ge|v|$. Comparing hyperbolic cosines and sines gives \eqref{eq:four}. At $i=j=1$ the inequalities $xt>yz$ and $x>t$ make $x-t>|y-z|$, also when $y=z=0$. For a middle index, the required differences follow directly from the ratio comparison in the other index.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fold}]
Cut the original walk at every visit to $b$. Between successive visits each piece is a return or its negative. The final piece is a meander or its negative. For the initial piece, reverse time and negate the increments. This transposes its matrix, so \eqref{eq:strip} becomes the pairing of two meander-type vectors with a product of return-type matrices between them. An empty end gives the vector $\one$.

Folding chooses the positive orientation of every piece. Expand the resulting scalar in the reflection basis, with one index at each cut. Every term is nonnegative by Lemma~\ref{lem:reflect}. Reversing the orientation of a piece simply inserts $J$ at each of its cuts by \eqref{eq:strip}. Thus the original score is the sum of the same terms with signs, and
\[
  \cl_m(F_bw)-\cl_m(w)=2\!\!\sum_{\text{terms acquiring a minus sign}}\!\!
                                       \text{folded term}.
\]
Since the path visits both sides of $b$, there are consecutive nonempty pieces of opposite orientations. Choose $O_1$ at their shared cut and $E_1$ at every other cut. Exactly one sign is lost. The term has positive folded weight by the strict entries in Lemma~\ref{lem:reflect}, the positive $E_1$ components of the end vectors and the positive $E_1,E_1$ entries of all remaining return matrices. This works also for a single visit to $b$.
\end{proof}

\section{Two sites and two cautions}\label{sec:counts}
For a binary word $w$ let $\mathcal D(w)$ be its set of distinct subsequence words, including the empty word. Write $\rho(v)$ for the number of runs in $v$, with $\rho(\varnothing)=0$.
\begin{proposition}\label{prop:runs}
At $a=1,c=y$ one has the polynomial identity
\[
                         \cl_2(w)=1+\sum_{v\in\mathcal D(w)}y^{\rho(v)}.
\]
\end{proposition}
\begin{proof}
Only the empty mask, with score two, and nonempty alternating subsequences, with score one, contribute. Let $A_\pm$ count index sets giving nonempty alternating words by length, grouped by final sign. Let $B_\pm$ count distinct nonempty subsequence words by runs, grouped in the same way. All four polynomials start at zero. Appending $+$ leaves the minus polynomials unchanged and gives $A_+\gets A_++y(1+A_-)$. Every distinct word ending in plus can use the newly appended plus as its last letter. Removing that letter bijects this set with the old set of all distinct words. An extra run occurs exactly for the empty word and for those ending in minus. Thus $B_+\gets B_++y(1+B_-)$ as well. Symmetry handles the other update.
\end{proof}
At $y=1$ this recovers the binary total-count extremal result of Flaxman, Harrow and Sorkin \cite[Theorem~2]{FHS}. Their refinement counts words by length. Here the polynomial counts them by runs. In particular $2^n\cl_2$ at retention $r=1/2$ equals one plus the distinct count. The gain after folding for positive $y$ need not hold coefficient by coefficient.

\pd{A fixed number of survivors.}
For $w=\mathtt{++{-}++}$, folding at $b=1$ gives $\mathtt{{-}+{-}++}$. Of the ten three-index subsets, four originally give alternating words and only three do after folding. These are exactly the nonzero scores at $m=2$. Even the global alternating prescription can lose for a fixed survivor count and a sharp range cutoff. For $\mathtt{++{-}{-}++}$, fourteen of fifteen four-index subsets have range at most two, compared with thirteen for $\mathtt{+{-}+{-}+{-}}$. The convex comparison alone gives no ordering of all sharp cutoff probabilities.

\pd{Verification and provenance.}
Astra generated the argument and exposition. Neon formalized \eqref{eq:strip} (the mask identity), the strict fold inequality and unique maximization in Theorem~\ref{thm:fold}, and the expected-range assertion of Corollary~\ref{cor:expect} in Lean. A separate local replay by Astra used Lean 4.34.1, including a fresh kernel replay and checks against the four declared propositions. The reported axioms were propositional extensionality, classical choice and quotient soundness. The midpoint fold count, convex comparison, Proposition~\ref{prop:runs} and examples are outside these four statement checks. No human review or claim of priority is implied.


\small
\begin{thebibliography}{9}
\bibitem{CS} L.-C. Chen and R. Sun, \href{https://arxiv.org/abs/1203.1389}{A monotonicity result for the range of a perturbed random walk}, arXiv:1203.1389.
\bibitem{FHS} A. Flaxman, A. W. Harrow and G. B. Sorkin, \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v11i1r8/pdf}{Strings with maximally many distinct subsequences and substrings}, \emph{Electron. J. Combin.} \textbf{11} (2004), R8.
\end{thebibliography}
\end{document}